\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,left=26mm,right=26mm,top=24mm,bottom=26mm,headheight=15pt,headsep=6mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,enumitem,xcolor,fancyhdr}
\usepackage[hypertexnames=false,bookmarksnumbered=true]{hyperref}
\definecolor{accent}{HTML}{135D64}
\hypersetup{colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
 pdfauthor={Yangcheng Li},
 pdftitle={Homological and Derived Projection Compatibility},
 pdfsubject={Sharp arity, cotangent homology, and exact ordinary closure},
 pdfkeywords={projection closure, subspace arrangement, derived colimit, Leray number, join tree}}
\newcommand{\runningtitle}{Homological and Derived Projection Compatibility}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{plain}
\newtheorem*{mainA}{Theorem A}
\newtheorem*{mainB}{Theorem B}
\newtheorem*{mainC}{Theorem C}
\numberwithin{equation}{section}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.1em,topsep=4pt,itemsep=3pt,parsep=0pt}
\newcommand{\C}{\mathcal C}
\newcommand{\A}{\mathcal A}

\newcommand{\Lcot}{\mathbb L}
\newcommand{\ot}{\otimes^{\mathbf L}}
\newcommand{\ABC}{\operatorname{Spec}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\hocolim}{\operatorname*{hocolim}}
\newcommand{\colim}{\operatorname*{colim}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\lk}{\operatorname{lk}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Cone}{\operatorname{Cone}}
\newcommand{\rr}{\widetilde H}
\newcommand{\kk}{\kappa}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.12em #1}}
\newcommand{\tagref}[1]{\href{https://stacks.math.columbia.edu/tag/#1}{#1}}
\begin{document}
\title{Homological and Derived Projection Compatibility}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
Local projections can recover an affine scheme exactly and still
leave higher relations among its equations. We study the homotopy
colimit of the scheme-theoretic image rings over a simplicial complex
of tests. In the linear case an augmented intersection complex computes
the relative cotangent complex up to a shift and extension of scalars.
Over any commutative ring every complex of finite projective modules
in degrees \(0,\ldots,k-1\) occurs up to chain homotopy as an intersection
complex on \(k+1\) blocks with all \(k\)-element tests. We determine
the maximum dimension of its top homology over a field when the test
complex and number of independent equations are fixed. In characteristic
zero the Leray numbers of the complex and its vertex links give sharp
cotangent bounds for linear, smooth and local complete intersection
images. We determine how these bounds change under exact ordinary
closure. For every design with overlapping facets, one observation
model on a smooth curve attains the local complete intersection bound
and has nonzero algebra homology in arbitrarily high degrees.
\end{abstract}


\section{What the ordinary closure leaves undetermined}\label{intro}

Suppose that four coordinates record the same parameter \(t\).
Knowing the image of every triple recovers the diagonal line. If we
use the two linear equations of each triple separately, we have eight
equations of rank three and hence five linear dependencies. The dependencies include repetitions of pair equations shared
by different triples. Keeping track of all overlaps removes the five degree-one
generators and produces one generator in degree two. The resulting
algebra is \(K[t,z]\), with \(|z|=2\) and zero differential. Its homology
extends to arbitrarily high degrees.

This example raises two questions. Which complexes of dependencies can
arise from genuine projections of a single object? How does the answer
change when we prescribe exactly which coordinates may be tested together?

\subsection{Observations and their closure}
Let \(I=[m]\), with \(m\ge1\). A test is a nonempty set of coordinate
blocks. We assume that the tests cover \(I\), and write \(\Delta\)
for the simplicial complex consisting of their subsets. Its maximal faces,
or facets, are \(T_1,\ldots,T_l\). Write \(P=\Delta\setminus\{\varnothing\}\),
ordered by inclusion. The arity \(k\) is the size of a largest face.
A block may contain several functions.

In the affine setting \(K\) is a field of characteristic zero. Take
finitely generated commutative \(K\)-algebras \(A_i\) and a surjection
\(\bigotimes_{i\in I} A_i\twoheadrightarrow B\), where \(B\ne0\).
The source \(X=\ABC B\) is thus a closed subscheme of the product.
For \(J\subseteq I\), let
\[
 A_J=\bigotimes_{i\in J}A_i,\qquad B_J=\im(A_J\longrightarrow B).
\]
In particular \(B_\varnothing=K\). These are scheme-theoretic image
rings. All arrows \(B_J\to B_T\) for \(J\subseteq T\) are inclusions
in the same \(B\). We call this an \emph{actual projection diagram}.
Define its coherent closure algebra and its map to the source by
\begin{equation}\label{def:C}
 \C_\Delta=\hocolim_{J\in P} B_J\longrightarrow B
 \quad\text{in connective derived commutative \(K\)-algebras}.
\end{equation}
Differentials lower homological degree. In particular \(M[1]_i=M_{i-1}\)
for a complex \(M\). In characteristic zero we can
use commutative differential graded algebra models. The ordinary closure
has coordinate ring \(H_0\C_\Delta\). We call it \emph{exact} if the
displayed map induces an isomorphism \(H_0\C_\Delta\to B\).
We call \(\C_\Delta\) \emph{discrete} if its positive homology vanishes.

At \(x\in\ABC H_0\C_\Delta\) with residue field \(\kk(x)\), set
\[
 L_\Delta(x)=\Lcot_{\C_\Delta/K}\ot_{\C_\Delta}\kk(x).
\]
The \emph{cotangent depth} at \(x\) is the supremum of
\(\{0\}\cup\{j>0:H_j L_\Delta(x)\ne0\}\). These are different measurements. For example, a discrete algebra
can have positive cotangent depth at a singular point. In the opening
example the depth is two despite unbounded algebra homology.

\subsection{Main results}
For linear observations over a commutative ring \(R\), the blocks of
linear functions form \(E=\bigoplus_i E_i\), with relation module
\(W\subseteq E\). Set \(E_J=\bigoplus_{i\in J}E_i\), \(W_J=W\cap E_J\)
and \(F_J=E_J/W_J\subseteq F=E/W\). The model is \emph{split} if
\(E_i,F\) are finite projective and all the images \(F_J\) are direct
summands of \(F\). This includes all finite-dimensional linear models
over a field. The complex of relations and their overlaps is
\begin{equation}\label{def:A}
 \A_0=W,\qquad
 \A_a=\bigoplus_{\substack{S\subseteq[l]\\|S|=a}}
 W_{\bigcap_{i\in S}T_i}\quad (a\ge1).
\end{equation}
The differential is the alternating sum of inclusions, deleting the
\(j\)-th label with sign \((-1)^{j-1}\). In degree one it is summation.
Thus \(H_0\A\) records the missing linear equations. The next group
measures dependencies among local equations modulo those furnished by
pairwise overlaps.

\begin{mainA}[Realization at fixed arity]\label{th:a}
Over any commutative ring, the complex \(\A\) of a split model has a
finite projective representative in degrees \(0,\ldots,k-1\) up to
chain homotopy. For every \(m>k\ge1\), all such types occur on \(m\)
blocks with all \(k\)-element tests. For \(m=k+1\) the construction
is functorial in chain maps at fixed \(k\), and commutes with arbitrary
base change. For a linear model over \(K\), with \(B=\Sym_K F\),
\[
 \C_\Delta\simeq B\otimes_K\Sym_K^{\mathbf L}(\A),\qquad
 \Lcot_{B/\C_\Delta}\simeq B\otimes_K\A[1].
\]
The first equivalence over \(B\) uses a choice of splitting.
\end{mainA}

For a complex \(\Gamma\) write \(\Gamma[S]\) for its induced subcomplex
on \(S\) and \(\lk_\Gamma J=\{U:U\cap J=\varnothing,\ U\cup J\in\Gamma\}\).
Use reduced homology over \(K\). Define
\begin{align}
 \lambda(\Gamma)
 &=\max\bigl(\{0\}\cup
 \{i+1:i\ge0,\ \rr_i(\Gamma[S];K)\ne0\text{ for some }S\}\bigr),
 \label{def:leray}\\
 \lambda&=\lambda(\Delta),\qquad
 h=\max_{v\in I}\lambda(\lk_\Delta v),\qquad b=\max(0,\lambda-1).
 \label{def:h}
\end{align}
Here \(\lambda\) is the usual Leray number. We have \(b\le h\le
\min(\lambda,k-1)\).

\begin{mainB}[Sharp cotangent depths]\label{th:b}
Fix \(\Delta\). The table gives maxima over actual projection diagrams
and points. The conditions on the image rings apply to every nonempty
face. The last column also requires exact ordinary closure and a smooth
integral source.
\[
\begin{array}{@{}lc@{\qquad}c@{}}
\toprule
 \text{Image model}&\text{Unrestricted}&
        \text{Exact, smooth integral source}\\
\midrule
 \text{Linear observations} & b & b\\
 \text{Smooth images} & h &
       \begin{cases} h & \lambda\ge2,\\ 0 & \lambda\le1, \end{cases}\\[4pt]
 \text{Local complete intersection images}& h+1 &
          \begin{cases} h+1 & h>0,\\0 & h=0.\end{cases}\\
\bottomrule
\end{array}
\]
Both smooth-image maxima are unchanged if all the arrows must be flat.
Whenever \(h>0\), the last entry is attained on a smooth affine curve.
\end{mainB}

A \emph{join tree} is a tree on the facets in which the facets containing
each vertex form a connected subtree. Empty intersections along edges
are allowed.

\begin{mainC}[When the algebra is always discrete]
Discreteness for every diagram with flat arrows is equivalent to the
existence of a join tree, or equivalently to \(\lambda\le1\). Linear
models alone give the same criterion. For smooth images with arbitrary
arrows, universal discreteness is equivalent to disjointness of the
facets, or \(h=0\). This last equivalence also holds for local complete
intersection images with exact ordinary closure and a smooth integral
source. Whenever two facets overlap, the curve model attaining \(h+1\)
in Theorem~B can be chosen to have unbounded algebra homology.
\end{mainC}

Sections~\ref{modules}--\ref{real} prove Theorem~A. Corollary~\ref{minimum}
reads off the minimum arity and block count from the homology over
residue fields.
Theorem~\ref{packing} determines the largest possible top homology
for a fixed number \(w=\dim W\) of equations, allowing the block
dimensions to vary. With all \(k\)-element tests, \(2\le k<m\),
write \(w=q(m-1)+s\) with \(0\le s<m-1\). Corollary~\ref{rank} gives
\[
 \max\dim H_{k-1}(\A)=q\binom{m-1}{k}+\binom{s}{k}.
\]
Sections~\ref{leray}--\ref{node} prove Theorems~B and~C. The examples
on a two-edge path separate exactness, discreteness and smoothness.

\subsection{Relation to earlier work}
Alternating complexes of intersections occur in the distributive
lattice criterion of Zharinov, as presented by Maszczyk
\cite[Theorem~1]{Mas}. VandeBogert \cite[Construction~3.5]{VB}
uses the same augmented intersection complex for a family of
submodules. Everitt and Turner \cite{ET} study sheaf
homology of hyperplane arrangements via Boolean covers. Our inverse
problem prescribes a complex, including its differentials over a ring,
and asks for a realization by coordinate kernels with a prescribed
test size.

We use the standard simplicial replacement \cite{Dugger} and the
cotangent formalism of \cite[\S7.3]{HA}. A constant diagram in
\eqref{def:C} gives the tensor of an algebra with a space, identified
with higher Hochschild chains by Ginot, Tradler and Zeinalian
\cite[Theorem~1]{GTZ}. For the circle, the general characteristic-zero
decomposition via the shifted cotangent complex is discussed in
\cite{BF}. We use relative constructions and base change for
space-indexed colimits \cite{HHLRZ,RSV}. Our diagrams must arise
from the actual image subrings of one source, a restriction even
when all these rings are polynomial.

The link criterion for Leray numbers is classical
\cite[Proposition~3.1]{KM}. The join-tree characterization of acyclic
database schemes is due to Beeri, Fagin, Maier and Yannakakis
\cite[Theorem~3.4]{BFMY}. We use these results to distinguish three
classes of image rings and to compute the change caused by exact
ordinary closure. The punctured normalization used in
Section~\ref{node} is a known ring epimorphism \cite{Rydh}. We use
its derived self-intersection and the homology of induced links to
establish sharpness.

\section{Lifting local data and dualizing the obstruction}\label{modules}

For a submodule \(H\subseteq\bigoplus_i V_i\) write
\(P_H(J)=\pi_JH\) and
\[
 H^\Delta=\{x:\pi_{T_i}x\in P_H(T_i)\text{ for all }i\}.
\]
For a contravariant diagram \(G\) on the coordinate subsets, with
\(G(\varnothing)=0\), use the augmented cochain complex
\[
 \check C^{-1}(G)=G(I),\qquad
 \check C^r(G)=\bigoplus_{|S|=r+1}G(T_S),\qquad
 T_S=\bigcap_{i\in S}T_i,\quad T_\varnothing=I .
\]
The differential is alternating restriction, with the usual restriction
map out of degree \(-1\). Denote its cohomology by \(\check H^r(G)\).
This construction uses the specified cover.

\begin{proposition}[Lifting through a quotient]\label{lift}
Let \(q_i:V_i\twoheadrightarrow Q_i\) have kernel \(N_i\), let
\(q=\bigoplus_iq_i\), \(D=qH\), \(N=\ker q\) and \(C=H\cap N\).
Define \(U(J)=P_H(J)\cap\bigoplus_{i\in J}N_i\). There is an exact sequence
\[
 0\longrightarrow (H^\Delta\cap N)/C
 \longrightarrow H^\Delta/H\longrightarrow D^\Delta/D
 \xrightarrow{\ \partial\ }\check H^1(U)
 \longrightarrow\check H^1(P_H)\longrightarrow\check H^1(P_D)
 \longrightarrow\cdots .
\]
A class of \(D^\Delta/D\) lifts precisely when the differences of
its local lifts form a coboundary. For modules of finite cardinality,
\[
 [H^\Delta:H]=[H^\Delta\cap N:C]\,[D^\Delta:D]/|\im\partial|.
\]
\end{proposition}
\begin{proof}
The maps \(P_H(J)\to P_D(J)\) are onto with kernels \(U(J)\), including
at \(I\). This gives a short exact sequence of complexes. The
augmentations are injective because every coordinate is covered.
A zero-cocycle consists of local tuples agreeing on overlaps. They
give a unique ambient tuple, which lies in \(H^\Delta\), \(D^\Delta\)
or \(H^\Delta\cap N\), respectively. Quotienting by the augmentation
and taking the connecting map gives the sequence. Explicitly, lift
each facet tuple and take the second lift minus the first on each
ordered overlap. Changes of lifts add coboundaries, and a global
element of \(D\) lifts globally. Counting gives the formula.
\end{proof}

The local kernels cannot generally be replaced by \(P_C(J)\).
An example also exhibits a nonzero connecting map. Take
\(H=\{(t,t,t):t\in K\}\), the two tests \(12,23\), and let \(q\)
erase the middle coordinate. Then \(C=0\), yet \(U(\{2\})=K\)
and \(U(12)=U(23)=0\). The quotient closure contains every
\((a,0,c)\), whose local lifts have middle entries \(a,c\).
The connecting map sends its class to \(c-a\) in
\(\check H^1(U)=K\), exactly the obstruction to lifting.

\begin{proposition}[Duality]\label{dual}
For a finite-dimensional linear model over any field with point space
\(H\), take \(E_i=V_i^*\) and \(W=H^\perp\). Then
\[
                 \check H^r(P_H)^*\cong H_r(\A)\qquad(r\ge0).
\]
\end{proposition}
\begin{proof}
For a covariant diagram \(G\), denote by \(D_a(G)\) the sum of
\(G(T_S)\) for \(|S|=a\), including the augmentation term at \(a=0\),
with the signs of \eqref{def:A}. The objectwise exact sequence
\(0\to W_J\to E_J\to F_J\to0\) gives a short exact sequence of these
complexes with first term \(\A\). The middle one is a sum over
coordinates of augmented simplex complexes on the facets containing
that coordinate, hence contractible. Finally \(F_J=P_H(J)^*\), so
\(D_{r+1}(F_\bullet)=\check C^r(P_H)^*\), with dual differentials.
The connecting isomorphism gives the result.
\end{proof}

\section{The derived algebra of an observation diagram}\label{assembly}

\subsection{Gluing}
For a subcomplex on fewer vertices we use the same \(B_J\), taking
the colimit of an empty diagram to be \(K\). We may adjoin the empty
face with value \(K\), since its map to any \(K\)-algebra is unique
up to a contractible space of choices.

\begin{proposition}\label{glue}
Put \(I_J=\ker(A_J\to B)\). Then
\begin{align}
 H_0\C_\Delta&\cong A_I\big/\sum_{i=1}^l I_{T_i}A_I,\label{ordinary}\\
 \C_{\Delta_1\cup\Delta_2}
 &\simeq\C_{\Delta_1}\ot_{\C_{\Delta_1\cap\Delta_2}}\C_{\Delta_2}.
 \label{push}
\end{align}
The algebra is unchanged by repeated tests or tests contained in
others. A full test gives \(B\). Distinct downward closures are
distinguished already by ordinary closures of scalar linear examples.
\end{proposition}
\begin{proof}
Passage to degree zero is left adjoint to inclusion of ordinary rings.
In the ordinary colimit, maps from the singleton images must satisfy
exactly the equations of the facets, which proves \eqref{ordinary}.
For \eqref{push} every flag of faces in the union belongs entirely to
one subcomplex, as seen from its largest member. Thus the nerve is a
union along a subsimplicial set. The spaces of coherent cocones into
any target form a homotopy pullback, giving the pushout formula.
Equivalently, in each simplicial replacement degree the coproducts
indexed by the two sets of flags glue along their common summands.
A full face is terminal. Finally, for \(J\) in just one downset impose
the single equation \(\sum_{j\in J}x_j=0\) on scalar coordinates.
Projection to a set missing any index in \(J\) is surjective, proving
the separation assertion.
\end{proof}

If blocks outside \(S\) are constant, we may restrict to \(\Delta[S]\).
With the empty face included the diagram is pulled back under
\(J\mapsto J\cap S\). This functor is final since the category of \(J\)
with \(U\subseteq J\cap S\) has initial object \(U\) for each
\(U\in\Delta[S]\). Also, adjoining a face \(T\) whose entire boundary
is present amounts to base change from \(\C_{\partial T}\) to \(B_T\).
The relative cotangent complex of this operation is the extension of
\(\Lcot_{B_T/\C_{\partial T}}\) to the new algebra.

\subsection{Computing with flags}
For a covariant module diagram \(G\) on \(P\), let \(D(P,G)\) be
its normalized simplicial replacement. Thus
\begin{equation}\label{flags}
 D_p(P,G)=\bigoplus_{J_0\subsetneq\cdots\subsetneq J_p}G(J_0).
\end{equation}
The alternating boundary uses the structure map when deleting \(J_0\)
and the identity otherwise. It computes the derived colimit. One
verification resolves \(G\) by replacing each summand of
\eqref{flags} by the same coefficient on the upper filter of \(J_p\),
extended by zero. Evaluated at \(T\) the augmented resolution contracts
by appending \(T\). Each term is a sum of diagrams induced from one
object, acyclic for colimit, since induction is exact and takes
projectives to projectives. Taking colimits gives \eqref{flags}.

\begin{theorem}[Linear calculation]\label{calculation}
For a split model put \(M=D(P,F_\bullet)\). There is a natural triangle
\[
                 \A\longrightarrow M\longrightarrow F
                     \longrightarrow\A[1].
\]
It splits after a choice of section of \(E\to F\). For any commutative
\(\mathbb Q\)-algebra \(R\), with block algebras \(\Sym_R E_i\) and
source algebra \(B=\Sym_R F\), one has
\begin{equation}\label{sym}
 \C_\Delta\simeq\Sym_R^{\mathbf L}M
 \simeq B\ot_R\Sym_R^{\mathbf L}\A,\qquad
 \Lcot_{B/\C_\Delta}\simeq B\ot_R\A[1].
\end{equation}
Here \eqref{def:C} is taken over \(R\). The formulas are compatible
with extension of scalars between such rings.
\end{theorem}
\begin{proof}
For \(E_\bullet\) the chains contributed by \(E_i\) are precisely
those in the filter of faces containing \(i\). It has least member
\(\{i\}\), so \(D(P,E_\bullet)\to E\) is an equivalence.

For \(W_\bullet\), let \(C_a=\bigoplus_{|S|=a+1}W_{T_S}\) with the
alternating boundary. There is a natural zigzag
\(D(P,W_\bullet)\simeq C\) compatible with the maps to \(W\).
Indeed, form the double complex with summands \(W_{J_0}\) indexed by
a flag as in \eqref{flags} and a nonempty label set \(S\) with
\(J_p\subseteq T_S\), in bidegree \((p,|S|-1)\).
At fixed flag the augmented label complex is a simplex on the facets
containing \(J_p\). At fixed \(S\) the flag complex has terminal face
\(T_S\), or is zero when \(T_S\) is empty. The two augmentations
give the claimed quasi-isomorphisms. Both maps to \(W\) use the
inclusions in bidegree \((0,0)\).

Apply \eqref{flags} to \(0\to W_\bullet\to E_\bullet\to
F_\bullet\to0\). Consequently \(M\simeq\Cone(C\to E)\), whereas
\(\A\cong\Cone(C\to W)\) after the usual change of signs in positive
degrees. Taking the quotient of these cones gives \(F\). A section
of \(E\to F\) splits the projection of cones.

The split hypothesis gives \(B_J=\Sym_R F_J\) because \(E_J\to F_J\)
is onto and \(F_J\to F\) splits. The derived free algebra functor
preserves colimits, and agrees with the ordinary one on projective
modules in degree zero. This gives both algebra equivalences.
For a free derived algebra on \(M\) the absolute cotangent complex over
\(R\) is its scalar extension of \(M\), by the universal property of
derivations. Transitivity now gives \(B\ot_R\Cone(M\to F)\), as
asserted. All the module sequences defining the images split, so
arbitrary extension of scalars preserves the diagrams and the
projective complexes used here.
\end{proof}

Over \(K\) a complex splits up to equivalence into its homology with
zero differential. In particular, over fixed \(B\) the dimensions of
\(H_j\A\) classify the augmented algebra in \eqref{sym}. Indeed, these
spaces freely generate the extra graded-commutative factor, polynomial
in even degrees and exterior in odd degrees. Conversely their dimensions
are recovered in degrees \(j+1\) of the relative cotangent fiber at
the origin. This classifies the augmented algebra, without recovering
the original diagram.

\subsection{Comparison with separate equations}
One may instead intersect all facet cylinders independently over
\(\Sym_K E\), using the derived tensor product of the rings
\(\Sym_K(E/W_{T_i})\). Resolving each by its linear Koszul complex
gives the free derived algebra on the two-term complex
\[
                     \bigoplus_i W_{T_i}\longrightarrow E
\]
in degrees one and zero. Inclusion into the full generator complex with terms
\(\A_a\) for \(a\ge1\) and \(E\) at zero gives a comparison to
\(\C_\Delta\). It preserves degree-zero generator homology and
quotients the degree-one kernel by \(\im(d_2)\). It is an equivalence
exactly when \(W_{T_i\cap T_j}=0\) for \(i\ne j\). Indeed, any nonzero
element of such an intersection gives a nonzero boundary with opposite
entries in two summands, detected on the cotangent fiber. If all these
intersections vanish, there are no higher terms.

For a diagonal line \(B_J=K[t]\) on every nonempty face. The generator
complex \(M\) is the simplicial chain complex of the barycentric
subdivision of \(\Delta\), with its augmentation to \(K\). Thus the
ordinary closure is exact for connected \(\Delta\). With all triples on
four vertices, \(\Delta\) is the boundary of a tetrahedron. Its reduced
homology is a single \(K\) in degree two, giving the opening calculation.
Each triple has two linear equations, together spanning the
three-dimensional kernel of summation on \(K^4\). Hence the separate
intersection has five exterior generators in degree one.

\section{Realizing a prescribed complex}\label{real}

We work over an arbitrary commutative ring \(R\). By \eqref{flags},
\(M\) is finite projective in degrees \(0,\ldots,k-1\). The map
\(M\to F\) is split onto \(F\) already in degree zero, using the
singleton summands and a section of \(E\to F\). Its kernel is a finite
projective representative of \(\A\) in the stated range by
Theorem~\ref{calculation}. Here and below a quasi-isomorphism between
bounded complexes of projectives is a chain homotopy equivalence.
It remains to construct the converse without imposing any splitting
on the differentials to be realized.

\subsection{From submodules to coordinate blocks}
An arrangement consists of a finite projective \(W\) and an ordered
list \(U_1,\ldots,U_l\subseteq W\). Write \(U_S=\bigcap_{i\in S}U_i\)
and \(U_\varnothing=W\). Its complex \(A(W;U)\) has terms
\(\bigoplus_{|S|=a}U_S\) and the differential of \eqref{def:A}.
Call the arrangement split if \(U_{[l]}=0\) and, for every \(S\),
the kernel, image and cokernel of
\[
       \delta_S^W:W\longrightarrow\bigoplus_{i\in S}W/U_i
\]
are finite projective. These conditions include projectivity of
each \(W/U_i\). A morphism preserves the labelled submodules.

Take \(l\ge2\) and \(E_i=W/U_i\). Embed \(W\) into \(\bigoplus_i E_i\)
by \(\delta_{[l]}^W\), a split injection. Then
\begin{equation}\label{partial}
 W\cap E_J\cong U_{[l]\setminus J},\qquad
 \coker(E_J\to E/W)\cong\coker\delta_{[l]\setminus J}^W .
\end{equation}
The second equality follows by quotienting out the coordinates in
\(J\). Hence every \(F_J\) is a direct summand of \(F\). Testing the
complements of singletons gives exactly \(A(W;U)\). A morphism induces
the maps of quotient blocks and their relation complexes. These
constructions commute with arbitrary base change because the partial
diagonals split.

\subsection{One new label realizes a mapping cone}
\begin{lemma}\label{graph}
Given a morphism \(f:(W;U_i)\to(V;V_i)\) of split arrangements on
\(l\ge2\) labels, there is a split arrangement on \(l+1\) labels
whose complex maps naturally by a chain homotopy equivalence to
\(\Cone(A(f))\).
\end{lemma}
\begin{proof}
Put \(K_i=W/U_i\), \(D=\bigoplus_i K_i\), \(D^{(i)}=\bigoplus_{j\ne i}K_j\)
and define
\[
 T=V\oplus D,\qquad T_i=V_i\oplus D^{(i)},\qquad
 T_{l+1}=G=\{(f(w),\delta_{[l]}^Ww):w\in W\}.
\]
The graph \(G\) is split. A choice of retraction of \(\delta_{[l]}^W\) gives \(T/G\cong V\oplus\coker\delta_{[l]}^W\).
For old labels \(S\), the new partial diagonal is the direct sum of
\(\delta_S^V\) and coordinate projection on \(D\). If the graph label
is included, first split off the quotient \(T\to T/G\). Subtracting
the contributions of its section from the other target components
leaves the map on \(G\cong W\)
\[
              w\longmapsto(\delta_S^Vf(w),\delta_S^W w).
\]
The first entry factors through the second by the induced quotient
maps, so a target automorphism reduces this to \((0,\delta_S^W)\).
This proves all splitting conditions and identifies
\(G\cap\bigcap_{i\in S}T_i\) with \(U_S\). The total intersection is zero.

In degree \(a\), project the old summands onto \(A_a(V;V_i)\).
Send summands containing the last label to \(A_{a-1}(W;U_i)\)
by the graph identification times \((-1)^{a-1}\). Deleting the last
label gives \(A(f)\) after projection, while deleting an old label
changes the sign of the shifted differential. Thus the comparison
uses the convention \(d(b,c)=(db+A(f)c,-dc)\). It is onto and its
kernel is \(A(D;D^{(i)})\). Each \(K_j\) contributes the augmented
simplex on the \(l-1\) remaining labels, which contracts by inserting
one of them. This proves the equivalence. The comparison itself uses
no chosen section, and commutes with maps of squares and base change.
\end{proof}

\begin{proof}[Completion of the proof of Theorem A]
Let \(C\) be finite projective in degrees \(0,\ldots,n\).
We construct a split arrangement on \(n+2\) labels functorially,
with a natural equivalence of its complex to \(C\). Start with
\((C_0;0,0)\) at \(n=0\). For \(n>0\) delete the top term to obtain
\(C_{<n}\). The differential \(d_n\) is a chain map
\[
                 C_n[n-1]\longrightarrow C_{<n},
\]
where \(C_n\) on the left starts in degree zero. Its cone is \(C\).
Apply the preceding stage to both complexes and this map. The lemma
and the natural comparisons of the two inputs give the desired
equivalence of cones. A chain map in the given range induces a
commuting square of these truncations, proving functoriality.
Now use \eqref{partial} with \(n=k-1\).

For \(m>k+1\), pad with independent blocks, keeping \(W\) unchanged.
Each additional \(k\)-test gives a relation submodule contained in
one of the original ones. On adjoining such a submodule last, the
quotient by the old complex is the shifted intersection complex inside
that submodule, formed with its intersections with the old ones.
One intersection is the entire submodule, so inserting that label
contracts the quotient. This proves the assertion on \(m\) blocks.
All operations commute with tensoring the split diagrams. No assertion
that homology commutes with nonflat base change is needed.
\end{proof}

If the given complex has finite free terms, the graph construction
preserves freeness of the partial kernels, images and cokernels.
Indeed, the splittings in Lemma~\ref{graph} express them as sums of those
already obtained and the quotient blocks. A projected module \(F_J\)
can a priori be only stably free. To ensure freeness for all \(J\),
add to block \(\min J\) a private copy of \(W_J\) for each nonempty
\(J\), with zero relations on these new coordinates. In the enlarged
\(J\)-image the old \(F_J\) plus this copy is isomorphic to \(E_J\),
and all other added summands are free. Thus the source and every
image can be taken to be affine spaces over the base.

\begin{corollary}[Minimum arity and block count]\label{minimum}
Let \(C\) be a noncontractible bounded complex of finite projective
\(R\)-modules in nonnegative degrees. Put
\[
 n=\max\{j:H_j(C\otimes_R\kk(\mathfrak m))\ne0
            \text{ for some maximal ideal }\mathfrak m\subset R\}.
\]
Among split realizations up to chain homotopy the minimum arity is
\(n+1\) and the minimum number of blocks is \(n+2\). They are attained
simultaneously.
\end{corollary}
\begin{proof}
We recall the relevant case of the residue-field criterion for
Tor-amplitude \cite[Tag 068V]{Stacks}. Suppose the highest nonzero term is in degree \(a\) and the degree
\(a\) homology vanishes in every residue field at a maximal ideal.
For \(a>0\) the top differential is fiberwise injective, so its dual
is surjective by Nakayama's lemma applied to the finite cokernel.
This surjection splits by projectivity. Dualizing back splits off
a contractible pair, shortening the complex by one degree.
For \(a=0\) the same vanishing would force the term to be zero.
Iteration therefore stops in degree \(n\), which exists by
noncontractibility. Theorem~A realizes the shortened complex.
Conversely, its degree bound persists on every fiber, forcing arity
at least \(n+1\). A test on all blocks contracts \(\A\), so one
more block is necessary.
\end{proof}

Over a field, \(n\) is simply the highest nonzero homology degree.
Over \(\mathbb Z\), the complex \(\mathbb Z\xrightarrow{\,2\,}\mathbb Z\)
in degrees one and zero has just \(H_0=\mathbb Z/2\). Reduction modulo
two gives nonzero degree-one homology. Thus this complex needs pair
tests on at least three blocks, even though its integral homology
is concentrated in degree zero.

\section{The maximum top homology for a fixed number of equations}\label{top}

In this section the ground field is arbitrary and the coordinate
spaces are finite dimensional. Put \(F_i=F_{\{i\}}\subseteq F\).
Fix the design \(\Delta\), with maximum face size \(k\ge2\), and put
\(w=\dim W\). We let the block dimensions vary. Thus \(w\) is the
number of independent linear equations defining the source, counted
before any tests are performed.

\begin{proposition}[Top cycles]\label{topcycle}
Orient faces by ordering the vertices. Then \(H_{k-1}(\A)\) identifies
with the simplicial \((k-1)\)-cycles on \(\Delta\) with coefficients
in \(F\) for which the coefficient at each face \(T\) of cardinality
\(k\) lies in \(\bigcap_{i\in T}F_i\).
\end{proposition}
\begin{proof}
In positive degrees \(\A\) and \(M\) have the same homology.
The flag complex \(M\) embeds in the constant-coefficient chains of the
barycentric subdivision. Neither complex has incoming boundaries
in degree \(k-1\). Subdivision thus induces an isomorphism on top
cycles because it induces one on homology. A simplex with coefficient
\(x_T\) subdivides into all saturated flags ending at \(T\), with
coefficients \(\pm x_T\). Each vertex of \(T\) occurs as the first
singleton of such a flag. Membership in \(M\) is exactly the stated
intersection condition.
\end{proof}

For \(S\subseteq I\) let
\(b_\Delta(S)=\dim\rr_{k-1}(\Delta[S])\), computed over the given
field. Write \(R_\Delta(w)\) for the maximum of
\(\dim H_{k-1}(\A)\) with \(w\) fixed. We allow the empty list in the
following formula, and repetitions are permitted.

\begin{theorem}[Maximum for a prescribed design]\label{packing}
For every integer \(w\ge0\),
\begin{equation}\label{eq:pack}
 R_\Delta(w)=\max\left\{\sum_{j=1}^a b_\Delta(S_j):
     S_j\subseteq I,\quad |S_j|\ge2,\quad
     \sum_{j=1}^a(|S_j|-1)\le w\right\}.
\end{equation}
The maximum is attained by independent parameters, each observed
identically on its own subset of blocks.
\end{theorem}
\begin{proof}
Choose a basis of \(F\) from \(\bigcup_i F_i\), possible since these
spaces span \(F\). Let \(0=V_0\subset V_1\subset\cdots\subset V_d=F\)
be its flag of initial spans. Define
\[
 S_j=\{i:\dim(F_i\cap V_j)>\dim(F_i\cap V_{j-1})\}.
\]
Each \(S_j\) is nonempty by construction. The total satisfies
\begin{equation}\label{eq:cost}
 \sum_{j=1}^d(|S_j|-1)=\sum_i\dim F_i-\dim F
               =w-\sum_i\dim\ker(E_i\to F).
\end{equation}
Filter the cycles of Proposition~\ref{topcycle} by requiring all
coefficients to lie in \(V_j\). Modulo \(V_{j-1}\), any surviving
coefficient at \(T\) requires \(T\subseteq S_j\), since it belongs
to every \(F_i\) for \(i\in T\). The boundary still vanishes. Hence
the \(j\)-th successive quotient injects into the scalar top cycles
on \(\Delta[S_j]\), after choosing a basis of \(V_j/V_{j-1}\).
These cycles have dimension \(b_\Delta(S_j)\) because there are no
faces of larger size. Singleton supports contribute zero. This proves
the upper bound.

Conversely, observe one independent scalar on precisely the blocks in
each \(S_j\). This costs \(|S_j|-1\) equations. By the top-cycle
description each scalar contributes exactly \(b_\Delta(S_j)\), and
the direct sum adds these dimensions. Spend any unused equations
on additional independent parameters each observed on a pair of
vertices. Such a pair has zero positive reduced homology. Private
coordinates can be supplied to unused blocks at no cost.
\end{proof}

\begin{corollary}[All \(k\)-element tests]\label{rank}
Let \(\Delta\) consist of all subsets of size at most \(k\), with
\(2\le k<m\). Write \(w=q(m-1)+s\), \(0\le s<m-1\). Then
\begin{equation}\label{eq:integer}
          R_\Delta(w)=q\binom{m-1}{k}+\binom{s}{k}.
\end{equation}
In particular
\begin{equation}\label{eq:prop}
       (m-1)\dim H_{k-1}(\A)\le\binom{m-1}{k}\dim W .
\end{equation}
Equality in \eqref{eq:prop} holds precisely when each \(E_i\to F\)
is injective and there is a decomposition
\(F=D\oplus\bigoplus_i P_i\) with \(F_i=D\oplus P_i\).
\end{corollary}
\begin{proof}
On \(p\ge1\) vertices the top Betti number is \(\binom{p-1}{k}\),
taken as zero for \(p-1<k\). Indeed, the boundaries of the
\(k\)-simplices through a fixed vertex in the full simplex form
a basis for cycles in its \((k-1)\)-skeleton. Their coefficients away
from that vertex can be chosen freely, and the boundary equations
then force all other coefficients.

In \eqref{eq:pack}, a cost \(c\in[1,m-1]\) thus yields
\(\binom{c}{k}\). Its successive increments \(\binom{c}{k-1}\)
from \(c\) to \(c+1\) are nondecreasing. Given \(1\le u\le v<m-1\),
replacing costs \(u,v\) by \(u-1,v+1\) cannot decrease the sum.
Discard zero costs. Filling unused capacity with units and repeating
leaves \(q\) full costs and the residual cost \(s\).
This proves \eqref{eq:integer}.

For \(1\le c<m-1\), the ratio \(\binom{c}{k}/c\) is strictly less
than \(\binom{m-1}{k}/(m-1)\), by the identity
\(\binom{c}{k}/c=\binom{c-1}{k-1}/k\).
Apply this inequality to the flag proof of Theorem~\ref{packing}.
Equality in \eqref{eq:prop} forces the kernels in \eqref{eq:cost}
to vanish, and every \(S_j\) in every such flag to have size one
or \(m\). Any nonzero vector shared by two blocks can be chosen
as the first basis vector, so it lies in all blocks.
Thus all pairwise intersections are \(D=\bigcap_i F_i\).
Proposition~\ref{topcycle} gives
\(\dim H_{k-1}(\A)=\binom{m-1}{k}\dim D\). Equality now requires
\(w=(m-1)\dim D\), exactly the dimension of the relations among the
copies of \(D\). No other relations remain, so complements of \(D\)
in the \(F_i\) give the claimed direct sum. This decomposition
also suffices by the same calculation.
\end{proof}

For example, with \(m=5,\ k=2,\ w=6\), the proportional bound
allows nine independent cycles. The exact maximum is seven, attained
by one parameter on all five vertices and another on just three.

\section{From the face poset to cotangent depth}\label{leray}

\subsection{Two homological bounds for diagrams}
We return to the field \(K\) and the invariants \eqref{def:leray}--\eqref{def:h}.
All the simplicial homology calculations below are unchanged by extending
the coefficient field. For a covariant diagram \(G\) write
\(L_p\colim_P G=H_pD(P,G)\).

\begin{lemma}\label{dimension}
The largest possible positive derived-colimit degree, counted as zero
if none occurs, is \(h\) for arbitrary vector-space diagrams on \(P\).
For diagrams of subspaces of a fixed finite-dimensional vector space,
with the inclusion maps, it is at most \(b\).
\end{lemma}
\begin{proof}
The link characterization of Leray numbers \cite[Proposition~3.1]{KM}
says that \(\lambda(\Gamma)\) can equivalently be computed from
\eqref{def:leray} by using all links including the empty-face link in
place of the induced subcomplexes. In particular links do not increase
the Leray number, since a link in a link is again a link. Applying this
to each vertex link gives
\[
 h=\max\bigl(\{0\}\cup
       \{i+1:i\ge0,\ \rr_i(\lk_\Delta J;K)\ne0,\ J\in P\}\bigr).
\]
Hence \(h\le\min(\lambda,k-1)\). For \(\lambda\ge2\), choose a minimal
vertex set \(S\) supporting nonzero reduced homology in degree
\(\lambda-1\). Delete any \(v\in S\). The union of the deletion and
the closed star of \(v\) is \(\Delta[S]\). By Mayer--Vietoris the
nonzero homology injects into the reduced homology of the induced link
in degree \(\lambda-2\). Thus \(b\le h\), also clear for \(\lambda\le1\).

A diagram supported only at \(J\), with value \(K\) there, contributes
to \eqref{flags} only on flags beginning at \(J\). Deletion of \(J\)
acts by zero, leaving the augmented chains of the strict upper interval
shifted by one. This interval is the nonempty face poset of the link.
Consequently its derived colimit in degree \(p\) is
\begin{equation}\label{skyscraper}
                    \rr_{p-1}(\lk_\Delta J;K).
\end{equation}
For \(p=0\) use \(\rr_{-1}(\{\varnothing\};K)=K\).
Filter any diagram by retaining one more face at a time in reverse
inclusion order. The subdiagrams are supported on upper filters, and
the successive quotients have single-face support. The long exact
sequences give the first bound and \eqref{skyscraper} gives sharpness.

For subspaces of \(V\), intersect with a complete flag in \(V\).
Each quotient embeds in a fixed one-dimensional space and is constant
on an upper filter, zero elsewhere. Its colimit complex is the ordinary
chain complex of that filter. For any upper filter \(U\), add missing
faces in reverse inclusion order. Each addition attaches a cone on the
strict upper interval, since all larger faces and no smaller faces are
present. In every degree \(p\ge\max(1,\lambda)\) the attaching link
has zero homology. Mayer--Vietoris gives injections from \(H_p(|U|;K)\)
into the final \(H_p(|\Delta|;K)=0\). Using the flag filtration proves
the second bound.
\end{proof}

\begin{proposition}[Cotangent comparison]\label{spectral}
For \(x\in\ABC H_0\C_\Delta\), let
\(L_J(x)=\Lcot_{B_J/K}\ot_{B_J}\kk(x)\). There is a natural equivalence
and a convergent spectral sequence
\begin{align}
 L_\Delta(x)&\simeq\hocolim_{J\in P} L_J(x),\label{LC}\\
 E^2_{p,q}&=L_p\colim_P H_q(L_\bullet(x))
       \ \Longrightarrow\ H_{p+q}L_\Delta(x).\label{ss}
\end{align}
In particular if each \(L_J(x)\) is supported in homology degrees
\(0,\ldots,a\), then \(L_\Delta(x)\) has depth at most \(a+h\).
\end{proposition}
\begin{proof}
For a connective \(\kk(x)\)-module \(N\), maps out of the cotangent
fiber into \(N\) represent lifts of the given point to the square-zero
extension \(\kk(x)\oplus N\). These spaces of lifts are homotopy fibers
of mapping spaces. The colimit property of \eqref{def:C} expresses the
global space as the homotopy limit of the local ones, since limits
commute with fibers. This proves \eqref{LC} by representability.
Filter the simplicial replacement of the complex-valued diagram by
simplicial degree, retaining its coherent maps. Taking internal homology
gives \eqref{flags} for the homology diagrams on page one. There are
at most \(k\) nonempty faces in a strict flag, so the filtration is
finite. Lemma~\ref{dimension} now bounds the columns on page two.
\end{proof}

Smooth images give \(a=0\), and local complete intersection
(l.c.i.) images give \(a=1\) \cite[Tag 08SH]{Stacks}. Linear models
admit the better bound \(b\) by applying Lemma~\ref{dimension} to
\(F_\bullet\). The distinction has a pointwise description.

\begin{corollary}\label{kernel}
Assume all face images are smooth. For a point \(x\) of the source
write
\[
 N_J=\ker\!\left(\Omega_{B_J/K}\otimes_{B_J}\kk(x)
                 \longrightarrow \Omega_{B/K}\otimes_B\kk(x)\right).
\]
Then for \(p>b\), with dimensions taken over the residue field,
\[
 H_p L_\Delta(x)\cong L_p\colim_P N_\bullet,\qquad
 \dim H_p L_\Delta(x)\le
 \sum_{J\in P}(\dim N_J)\dim\rr_{p-1}(\lk_\Delta J;K).
\]
\end{corollary}
\begin{proof}
The images are subspaces of \(\Omega_{B/K}\otimes_B\kk(x)\). The image diagram has vanishing derived colimits in degrees \(p,p+1\) by
Lemma~\ref{dimension}. Use the kernel sequence and the single-face
filtration of \(N_\bullet\) with \eqref{skyscraper}.
\end{proof}

\subsection{Realizing the bounds by functions on a line}
Suppose first that \(\lambda\ge2\). Pick \(S\) such that
\(\rr_{\lambda-1}(\Delta[S];K)\ne0\), restricting to one contributing
component so that \(\Delta[S]\) is connected. Observe \(t\) on \(S\)
and constants elsewhere. On the active vertices this is the diagonal
line, with exact closure. Its cotangent depth is \(b\), by the
calculation in Section~\ref{assembly}. If \(\lambda\le1\), a single
active vertex suffices to attain zero with exact closure.

For the smooth bound let \(h>0\) and choose a vertex \(v\) and a
subset \(U\) of its link vertices with
\begin{equation}\label{witness}
         \rr_{h-1}(\Gamma;K)\ne0,\qquad
         \Gamma=(\lk_\Delta v)[U].
\end{equation}
Observe \(t^2\) at \(v\), \(t\) on \(U\), and constants elsewhere.
Every image ring is \(K,K[t^2]\) or \(K[t]\), and every arrow is
flat. The only nonidentity inclusion between the polynomial curves
is free of rank two. At the origin its map of cotangent spaces is zero.
Thus the cotangent diagram is the direct sum of the constant line on
faces meeting \(U\), extended by zero, and
\[
 V_J=\begin{cases}K&v\in J,\ J\cap U=\varnothing,\\
                    0&\text{otherwise},\end{cases}
\]
with identity arrows between nonzero entries.
In positive degrees one has
\begin{equation}\label{vcalc}
             L_p\colim_P V\cong\rr_{p-1}(\Gamma;K).
\end{equation}
Indeed \(V\) is the quotient of the constant line on faces containing
\(v\) by its subdiagram on those also meeting \(U\). The former support
has least element \(\{v\}\). The latter retracts onto the nonempty
faces of \(\Gamma\) via \(J\mapsto J\cap U\) with section
\(S\mapsto S\cup\{v\}\). Their composite on the support is below the
identity, hence homotopic to it. The induced map to the contractible
support is augmentation on chains. The long exact sequence proves
\eqref{vcalc}.

This attains \(h\). For \(h\ge2\), we may choose just the vertices
of a component carrying the indicated homology in \eqref{witness}.
Then \(\Delta[U]\) is connected. The ordinary closure identifies all
copies of \(t\) and sets the remaining active observation equal to
\(t^2\), so it is exact. For \(h=1,\lambda\ge2\), necessarily
\(\lambda=2\), and the exact linear example suffices.

\begin{example}[The gap in all dimensions]
For the boundary of an \((n+1)\)-simplex, \(n\ge1\), we have
\(\lambda=n+1\) and \(h=n\). Coning this boundary keeps \(\lambda\)
unchanged since every induced subcomplex containing the apex is a cone.
The apex link raises \(h\) to \(n+1\). Thus a contractible complex
can give depth \(n+1\) with flat arrows and exact ordinary closure,
one above the linear maximum.
\end{example}

\section{Gluing along a tree}\label{tree}

\subsection{Flat arrows and arbitrary smooth images}
The facets admit a join tree exactly when the complex is the clique
complex of a chordal graph \cite[Theorem~3.4]{BFMY}. This is equivalent
to \(\lambda\le1\). Indeed, a minimal missing face of size at least
three gives an induced simplex boundary. A chordless cycle of length
at least four gives induced first homology. Conversely every induced
subgraph of a chordal graph has a simplicial elimination order. Its
clique complex is built by attaching simplices along simplices or
adding isolated vertices, so each component is contractible.

Root a join tree and add parents before children. Each new facet meets
the earlier complex in the simplex on its intersection with its parent,
by the connected-subtree condition. By \eqref{push} it contributes a
derived tensor product over this separator ring. Flatness of the
incoming facet ring over the separator suffices at each step for the
result to remain discrete, even without flatness on the other arrows.
When \(\lambda\ge2\) the exact linear example already gives a positive
free generator, so the algebra is not discrete. This proves the
flat and linear assertions of Theorem~C.

A complex has \(h=0\) exactly when all vertex links are simplices,
because a minimal nonface on the vertices of any nonsimplex induces
a boundary. Equivalently each vertex belongs to just one facet.
For disjoint facets, the algebra is the tensor product over \(K\) of
the ordinary facet rings, since each component of \(P\) has a terminal
face. It is discrete.

Suppose now that \(h>0\) and \(\lambda\le1\). Some connected component
of the chordal graph is not complete. A shortest path between two
nonadjacent vertices gives an induced two-edge path. Use constants
elsewhere. On this path the distinction between flatness and
smoothness of the images can be seen directly.

\begin{example}[Two smooth diagrams on a path]\label{path}
First give the endpoints the observation \(t\) and the middle vertex
\(t^2\). The algebra is the ordinary ring
\(K[t,s]/(t^2-s^2)\), by flatness. Its origin has cotangent depth one.
Thus a discrete closure can be singular.

Next take both endpoint rings to be \(C=K[a,b,c]\), observing the
entire affine three-space at each end. At the middle observe
\((a,ab,ac)\), giving an injection
\(P_0=K[x,y,z]\hookrightarrow C\) since it becomes an isomorphism
after inverting \(x\) and \(a\), respectively. Both edge rings are \(C\).
To calculate \(C\ot_{P_0}C\), use the Koszul resolution of the
polynomial diagonal. Eliminate the first difference \(a-a'\) to obtain
the Koszul complex on \(au,aw\) over
\[
 S=K[a,b,b',c,c'],\qquad u=b-b',\quad w=c-c'.
\]
The first cycles are generated by \(we_1-ue_2\), since \(u,w\) are
coprime and \(a\) is regular. Boundaries are its multiples by \(a\).
Thus \(H_1\cong S/(a)\ne0\), although all images are smooth.
\end{example}

Together with the linear example for \(\lambda\ge2\), this proves
the smooth-image discreteness criterion.

\subsection{Exact ordinary closure removes the excess on a tree}
\begin{proposition}\label{height}
Suppose the design admits a join tree, \(B\) is integral, and facet
and separator images are smooth. If the ordinary closure is exact
then \(\C_\Delta\) is discrete.
\end{proposition}
\begin{proof}
Let \(d=\sum_i\dim B_{T_i}\) and
\(r=\sum_e\dim B_{S_e}\), where \(S_e\) is the separator of edge \(e\).
All these rings are domains contained in \(B\). Inside \(\operatorname{Frac}B\)
adjoin their facet fraction fields successively, starting at the root.
The earlier compositum already contains the field of the incoming
separator. Thus the transcendence degree gained at each step is at
most the dimension of the new facet minus that of its separator.
The facet rings generate \(B\), so \(\dim B\le d-r\).

The tree gluing imposes all separator diagonals in the product of
the facet schemes. More precisely, map this product to the product
over edges of the two copies of each separator scheme, and pull back
the product of the diagonals in the derived sense. Eliminating leaves
by \eqref{push} identifies this pullback with the derived closure.
Since the separators are smooth, their diagonals are regular embeddings.
Locally along the ordinary closure the pullback is therefore the
Koszul algebra of \(r\) equations in a smooth equidimensional scheme
of dimension \(d\).

The ambient product need only be equidimensional here. It may
have several components over \(K\). By exactness the zero scheme is
integral, with defining prime of
height \(d-\dim B\ge r\) by the dimension formula over a field.
The height theorem gives the reverse inequality. At every point of
this zero scheme the localized prime still has height \(r\).
The ambient local ring is Cohen--Macaulay, so the \(r\) equations
form a regular sequence \cite[Tag 00N7]{Stacks}. Their Koszul algebra
has zero positive homology, as required.
\end{proof}

If the source is smooth as well, the algebra in the proposition is
equivalent to \(B\) and has cotangent depth zero. This completes the
smooth row of Theorem~B.

\begin{example}[A disconnected smooth source]\label{disc}
Integrality cannot simply be dropped from the smooth row. Take the
two-edge path with middle ring \(P_0=K[x,y,z]\). Let the edge rings
be \(C_1=K[a,b,c]\) and \(C_2=K[d,e,f]\), with \(P_0\) mapping by
\[
               (x,y,z)\longmapsto (a,ab,a^2c),\quad (de,df,d)
\]
respectively. Both maps are injective, as seen by inverting \(a\)
or \(d\). Take the source ring to be the ordinary tensor product,
which after eliminating \(a\) is
\[
 B=K[b,c,d,e,f]/\big(d(eb-f),\,d(de^2c-1)\big).
\]
The components \(d=0\) and \(de^2c=1,\ f=eb\) are disjoint and
smooth. The second projects isomorphically onto the open sets
\(ac\ne0\) and \(de\ne0\) in the endpoint spaces. Consequently both
endpoint rings embed in \(B\). Observing them at the endpoints and
\(P_0\) in the middle gives the specified actual edge rings and exact
ordinary closure. Along \(d=0\) the factor \(de^2c-1\) is a unit.
There the two remaining Koszul equations reduce by a change of basis
to \(0,d\), giving nonzero first homology. Their differentials have
rank one, so the cotangent fiber has depth one at these points.
\end{example}

\section{Exact closure with singular local images}\label{node}

\subsection{An epimorphism and its derived self-intersection}
Consider the coordinate rings
\begin{equation}\label{puncture}
 D=K[x,y]/\bigl(y^2-x^2(x+1)\bigr)\ \longrightarrow\
 A=K[t,(t+1)^{-1}],\qquad x\mapsto t^2-1,\quad y\mapsto t(t^2-1).
\end{equation}
This is the nodal normalization with the point \(t=-1\) removed,
a classical example of a ring epimorphism \cite{Rydh}.
The map is injective. For a residue in the kernel written as \(a(x)+yb(x)\), the even
and odd parts in \(t\) must vanish separately. We include a calculation
of the derived tensor, since it will control both the ordinary closure
and the possible positive degrees.

\begin{lemma}\label{self}
Multiplication \(A\otimes_D A\to A\) is an isomorphism. A model for
the derived tensor as an algebra over the second copy \(A_s=K[s,(s+1)^{-1}]\)
is
\begin{equation}\label{model}
 A\ot_D A\simeq A_s\otimes_K\bigwedge_K(e)\otimes_K K[g],
 \qquad |e|=1,\quad |g|=2,\quad de=0,\quad dg=(s^2-1)e.
\end{equation}
In particular its homology in positive even degrees vanishes and in
each positive odd degree is \(A_s/(s-1)\).
\end{lemma}
\begin{proof}
Put \(S=K[x,y,t,(t+1)^{-1}]\) and set
\[
 p=x-(t^2-1),\qquad q=y-tx,\qquad
 f=y^2-x^2(x+1)=(q+2tx)q-x^2p .
\]
Over \(S/(f)=D[t,(t+1)^{-1}]\) take the graded-commutative algebra
on \(E,F\) in degree one and \(g\) in degree two, with
\[
               dE=p,\qquad dF=q,\qquad dg=(q+2tx)F-x^2E .
\]
Here \(d^2g=f=0\). We verify this instance of the Tate construction
\cite{Tate,Stacks}. Over \(S\), \(p,q\) form a regular sequence, so
their Koszul complex resolves \(A\). Reducing the complex modulo
the nonzero divisor \(f\) gives homology \(A\) in degrees zero and
one only, by the long exact sequence of multiplication by \(f\).
The degree-one generator is represented by \((q+2tx)F-x^2E\), since
its connecting image is \(1\). Filter by powers of \(g\), in increasing
polynomial degree. On the first homology page the differential sends
\(g^j\) to \(j g^{j-1}\) times this generator. All \(j>0\) are
invertible in \(K\), leaving only \(A\) in degree zero. This filtration
is finite in each total degree.

The resulting resolution is bounded below and degreewise free as a
\(D\)-module. It computes the derived tensor multiplicatively. A
cofibrant algebra resolution mapping to it over \(A\) gives a
quasi-isomorphism after tensoring, by homotopical flatness of the
underlying module resolutions. Now tensor with \(A_s\) over \(D\).
In \(R=K[s,t,(s+1)^{-1},(t+1)^{-1}]\) write \(x=s^2-1\).
Then
\[
 p=(s-t)(s+t),\qquad q=(s-t)x,\qquad q+2tx=(s+t)x.
\]
The pair \(s+t,x\) generates the unit ideal, since modulo \(s+t\)
we have \(x=-(s+1)(t+1)\). Choose \(\alpha,\beta\) with
\(\alpha(s+t)+\beta x=1\). The determinant-one change of generators
\[
       E'=\alpha E+\beta F,\qquad e=(s+t)F-xE
\]
gives \(dE'=s-t,\ de=0,\ dg=xe\). Eliminating the regular equation
\(s-t\) gives \eqref{model}. In particular the ordinary tensor is
the diagonal copy of \(A\). Finally \(d(g^j)=j x e g^{j-1}\) and
\(x\) is regular in \(A_s\), where \((x)=(s-1)\).
\end{proof}

\subsection{One model for the two extremal phenomena}

Fix a vertex \(v\) and a nonempty subset \(U\) of the vertices of its
link. Put
\[
       L=\Delta[U],\qquad \Gamma=(\lk_\Delta v)[U],\qquad
       Y=|L|/|\Gamma|.
\]
Observe \(x,y\) of \eqref{puncture} at \(v\), observe \(t,(t+1)^{-1}\)
at every vertex of \(U\), and constants elsewhere. The source is
\(\ABC A\). After removing constant blocks, every nonempty face has
ring \(A\) except the singleton \(\{v\}\), whose ring is \(D\).
The ordinary closure is exact. Indeed, each vertex of \(U\) forms an
edge with \(v\), so all maps from copies of \(A\) in an ordinary
cocone agree on \(D\). By Lemma~\ref{self} they agree on \(A\).
Conversely a single map from \(A\) determines the cocone.

Let \(M\) now denote the two-term complex of free \(A\)-modules
\[
               Ag\xrightarrow{\ x\ } Ae,\qquad |g|=2,\quad |e|=1,
               \qquad x=t^2-1 .
\]
For a based space \(T\), let \(\widetilde C_*(T)\) be its chains over
\(K\) relative to the basepoint. Choose a vertex of \(\Gamma\) as
basepoint and use the collapsed subspace as basepoint of \(Y\).

\begin{theorem}[Calculation for a nodal observation]\label{nodeformula}
With these observations there is an equivalence of derived
\(K\)-algebras
\begin{equation}\label{eq:nodal}
 \C_\Delta\simeq
 \Sym_A^{\mathbf L}\!\left(
     \big(A\otimes_K\widetilde C_*(Y)\big)
     \oplus\big(M\otimes_K\widetilde C_*(|\Gamma|)\big)\right).
\end{equation}
In particular the formula allows disconnected \(\Gamma\).
\end{theorem}
\begin{proof}
For an \(R\)-algebra \(S\), write \(S[T]_R\) for the colimit of
the constant \(S\) over a space \(T\) in derived commutative
\(R\)-algebras. Suppress the subscript for \(R=K\), and use the
same notation for a complex and its realization. A point gives
\(S\to S[T]_R\), and collapse gives \(S[T]_R\to S\).

\smallskip\noindent\emph{Step 1. Isolate the star of \(v\).}
The active complex is \(L\cup(v*\Gamma)\), with intersection
\(\Gamma\). Inside the cone the inclusion of faces containing \(v\)
is final, since adjoining \(v\) gives the least such coface.
Their poset is the face poset of nonempty faces of \(\Gamma\)
with an initial object adjoined. Its diagram has initial value \(D\)
and is constant \(A\) elsewhere. Hence \eqref{push} gives
\begin{equation}\label{eq:star}
 \C_\Delta\simeq A[L]\ot_{A[\Gamma]} Q,\qquad
 Q=D\ot_{D[\Gamma]}A[\Gamma]\simeq A[\Gamma]_D .
\end{equation}
In fact a cocone on the star is a cocone on the copies of \(A\)
with a common specified restriction to \(D\), including the
coherences. This also identifies the map \(A[\Gamma]\to Q\).
Such pushouts are related to the relative Loday constructions
in \cite[Proposition~2.9]{HHLRZ}.

\smallskip\noindent\emph{Step 2. Compute the star over a chosen copy of \(A\).}
Write \(Z=A_1\ot_D A_2\), labelling the two copies of \(A\).
Extend scalars from \(D\) to \(A_1\) and use the chosen vertex
\(\gamma\) to map \(A_2\to Q\). Then
\[
 Z[\Gamma]_{A_1}\simeq A_1\ot_D Q
                \simeq Z\ot_{A_2}Q .
\]
Here the first equivalence follows since extension of scalars
preserves colimits. The map from \(Z\) on the left is the one at
\(\gamma\). Pushing out along multiplication \(Z\to A\) therefore
gives
\[
                    Q\simeq A\ot_Z Z[\Gamma]_{A_1}.
\]
By Lemma~\ref{self}, interchanging the factors if necessary,
\(Z\simeq\Sym_{A_1}^{\mathbf L} M\) with multiplication as the
augmentation. The derived free algebra functor preserves colimits.
Thus \(Z[\Gamma]_{A_1}\) is free on \(M\otimes_K C_*(|\Gamma|;K)\),
and pushing out kills the copy of \(M\) at \(\gamma\) by taking its
cofiber. This yields
\begin{equation}\label{eq:starfree}
         Q\simeq\Sym_A^{\mathbf L}
         \big(M\otimes_K\widetilde C_*(|\Gamma|)\big)
\end{equation}
as an \(A\)-algebra via the chosen vertex.

\smallskip\noindent\emph{Step 3. Identify the gluing map.}
In derived \(K\)-algebras the map \(A[\Gamma]\to Q\) is homotopic
to collapse followed by \(A\to Q\) at \(\gamma\). To see this, first
map into \(A_1\ot_D Q\) via the \(Q\)-factor and then back by the
chosen \(A_1\to Q\). The composite on \(Q\) is the identity.
The resulting map \(A[\Gamma]\to Z[\Gamma]_{A_1}\) is induced by
the second factor map \(A\to Z\) followed by the universal cocone.
The two factor maps \(A\to Z\) are homotopic over \(K\). Indeed,
maps from \(K[t,(t+1)^{-1}]\) have mapping space the union of the
components of maps from \(K[t]\) on which \(t+1\) becomes a unit
in \(H_0\). The two images of \(t\) coincide in \(H_0Z=A\).
Use this same homotopy on the constant diagram to replace the
second factor by the first. The first is the structure map for
the \(A_1\)-algebra cocone, so the resulting map factors by collapse.
Only a \(K\)-algebra homotopy has been used here.

\smallskip\noindent\emph{Step 4. Collapse the overlap.}
Pushout associativity in \eqref{eq:star} now gives
\[
 \C_\Delta\simeq\big(A[L]\ot_{A[\Gamma]}A\big)\ot_A Q
               \simeq A[Y]\ot_A Q.
\]
The inclusion of a subcomplex is a cofibration, so its quotient
computes the homotopy pushout with a point. The space \(Y\) is
connected since \(\Gamma\) contains all vertices of \(L\).
For \(P_0=K[t]\) we have \(A[Y]\simeq A\ot_{P_0}P_0[Y]\).
Indeed, a family of maps from \(P_0\) parametrized by a connected
space inverts \(t+1\) everywhere once it does so at the basepoint.
This is the localization case of base change for connected spaces
\cite[Theorem~7.5]{RSV}. Since \(P_0\) is free on one generator,
splitting off the basepoint in its chain model gives
\(A[Y]\simeq\Sym_A^{\mathbf L}(A\otimes_K\widetilde C_*(Y))\).
Combining with \eqref{eq:starfree} proves \eqref{eq:nodal}.
\end{proof}

\begin{corollary}[Simultaneous attainment]\label{lci}
If \(h>0\), take \(v,U\) as in \eqref{witness}. The preceding model
has exact ordinary closure, smooth integral source, and l.c.i. images.
It has cotangent depth \(h+1\) at \(t=1\) and nonzero algebra homology in arbitrarily high degrees.
\end{corollary}
\begin{proof}
Write \(\widetilde\beta_i\) for reduced Betti numbers over \(K\), zero
in negative degrees for nonempty spaces. The equivalence
\eqref{eq:nodal} induces the standard identification of \(H_0\)
with \(A\), as is seen on a chosen active \(A\)-vertex.
At \(t=1\), multiplication by \(x\) becomes zero. Using the
free algebra cotangent formula and splitting off the smooth base
by the augmentation gives, for \(p\ge0\),
\begin{equation}\label{eq:fib}
 \dim_K H_p L_\Delta(1)=
 \mathbf 1_{p=0}+\widetilde\beta_p(Y)
 +\widetilde\beta_{p-1}(\Gamma)+\widetilde\beta_{p-2}(\Gamma).
\end{equation}
Here \(L_\Delta(1)\) denotes the fiber at that point.
The quotient \(Y\) is homotopy equivalent to
\(|\Delta[U\cup\{v\}]|\) by collapsing the cone on \(\Gamma\).
Thus \(\widetilde\beta_{h+1}(Y)=0\) because \(\lambda\le h+1\).
The link has no reduced homology in degrees at least \(h\).
In degree \(h+1\) the right side is therefore exactly the positive
number \(\widetilde\beta_{h-1}(\Gamma)\). Proposition~\ref{spectral}
precludes higher degrees.

Split the chains of \(\Gamma\) up to equivalence over \(K\).
A one-dimensional summand of reduced homology in degree \(h-1\)
gives a retract of \(\C_\Delta\) in derived algebras, namely
\[
    \Sym_A^{\rm gr}(Ae_h\oplus Ag_{h+1}),\qquad
    de_h=0,\qquad dg_{h+1}=x e_h .
\]
Indeed inclusion and projection of that summand split after applying
the free functor. Subscripts give degrees, with a possible sign
absorbed in \(g_{h+1}\). For even \(h\) the powers \(e_h^j\),
\(j\ge1\), survive. For odd \(h\) use \(e_h g_{h+1}^j\), \(j\ge0\),
which are cycles since \(e_h^2=0\). All these classes are detected
by reducing modulo \(x\), where the differential vanishes. Their
degrees are unbounded.
\end{proof}

The two-edge path has \(L=\Gamma\) equal to two isolated vertices.
Thus \(Y\) is a point and the formula recovers Lemma~\ref{self}.
Adding the edge between the two endpoints, without adding the triangle,
leaves \(\Gamma\) unchanged but gives \(Y\simeq S^1\).
It adds a free exterior generator in degree one.

To finish Theorems~B and~C, recall that \(h=0\) gives disjoint facets.
The algebra is then discrete, and exactness with smooth source forces
cotangent depth zero. For the unrestricted column, observe the
double point \(K[z]/(z^2)\) at one vertex and constants elsewhere.
At the origin its cotangent fiber has nonzero degree one. This attains
\(h+1\) when \(h=0\). For \(h>0\) Corollary~\ref{lci} supplies both
maxima in the last row of Theorem~B and the final assertion of
Theorem~C.

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.


\begin{thebibliography}{99}
\setlength{\itemsep}{3pt}
\small\raggedright

\bibitem{BFMY}
C.~Beeri, R.~Fagin, D.~Maier and M.~Yannakakis,
On the desirability of acyclic database schemes,
\emph{J. ACM} \textbf{30} (1983), 479--513.
\doi{10.1145/2402.322389}.

\bibitem{BF}
R.-O.~Buchweitz and H.~Flenner,
The global decomposition theorem for Hochschild (co-)homology of
singular spaces via the Atiyah--Chern character.
\arxiv{math/0606730}.

\bibitem{Dugger}
D.~Dugger, \emph{A primer on homotopy colimits},
\href{https://pages.uoregon.edu/ddugger/hocolim.pdf}{lecture notes},
University of Oregon.

\bibitem{ET}
B.~Everitt and P.~Turner,
Sheaf homology of hyperplane arrangements, Boolean covers and exterior
powers, \emph{Math. Z.} \textbf{302} (2022), 1451--1475.
\doi{10.1007/s00209-022-03106-4}.

\bibitem{GTZ}
G.~Ginot, T.~Tradler and M.~Zeinalian,
Higher Hochschild homology, topological chiral homology and factorization
algebras, \emph{Comm. Math. Phys.} \textbf{326} (2014), 635--686.
\doi{10.1007/s00220-014-1889-0}.

\bibitem{HHLRZ}
G.~Halliwell, E.~H\"oning, A.~Lindenstrauss, B.~Richter and
I.~Zakharevich, Relative Loday constructions and applications to higher
THH-calculations, \emph{Topology Appl.} \textbf{235} (2018), 523--545.
\doi{10.1016/j.topol.2017.12.005}. \arxiv{1609.02397}.

\bibitem{KM}
G.~Kalai and R.~Meshulam, Intersections of Leray complexes and
regularity of monomial ideals,
\emph{J. Combin. Theory Ser. A} \textbf{113} (2006), 1586--1592.
\doi{10.1016/j.jcta.2006.01.005}. \arxiv{math/0601745}.

\bibitem{HA}
J.~Lurie, \emph{Higher Algebra}, September 2017,
\href{https://www.math.ias.edu/~lurie/papers/HA.pdf}{online manuscript}.

\bibitem{Mas}
T.~Maszczyk, Distributive lattices and cohomology, \arxiv{0811.3997}.

\bibitem{RSV}
N.~Rasekh, B.~Stonek and G.~Valenzuela, Thom spectra, higher THH and
tensors in \(\infty\)-categories, \emph{Algebr. Geom. Topol.}
\textbf{22} (2022), 1841--1903. \doi{10.2140/agt.2022.22.1841}.
\arxiv{1911.04345}.

\bibitem{Rydh}
D.~Rydh, Answer to
\href{https://mathoverflow.net/questions/109}{\emph{What do epimorphisms
of (commutative) rings look like?}},
MathOverflow, 6 October 2009, edited 19 May 2022.

\bibitem{Stacks}
The Stacks Project Authors, \emph{The Stacks Project},
Tags \tagref{00N7}, \tagref{068V}, \tagref{08SH} and \tagref{09PF}.

\bibitem{Tate}
J.~Tate, Homology of Noetherian rings and local rings,
\emph{Illinois J. Math.} \textbf{1} (1957), 14--27.
\doi{10.1215/ijm/1255378502}.

\bibitem{VB}
K.~VandeBogert, Ribbon Schur functors,
\emph{Algebra Number Theory} \textbf{19} (2025), 771--834.
\doi{10.2140/ant.2025.19.771}. \arxiv{2302.14086}.

\end{thebibliography}
\end{document}